\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,geometry,microtype,tikz}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\DeclareMathOperator{\chst}{ch_{st}}
\title{Star coloring graphs without the smallest two-branched tree}
\author{Zackary Loevseth\\[2pt]\small Independent researcher, Los Angeles, CA, USA}
\date{December 2026}
\begin{document}\maketitle
\begin{abstract}
Choi, Kim and Park, and Park and Sano, determined the graphs $F$ for which the star chromatic number, and its list version, is bounded on the class of $F$-free graphs. For a forest $F$ on $f$ vertices with this property, Park and Sano proved the bound $(f-1)^2$. The smallest such tree with two vertices of degree at least three is a path on three vertices with two further leaves at each end. It has seven vertices, so their bound is $36$. We show that the exact value is $6$: every graph without this tree has a star coloring from any lists of six colors, and $K_6$ needs six. The coloring is greedy, in an auxiliary graph in which every nonempty set of vertices contains a vertex with at most five neighbors in the set.
\end{abstract}

\section{Result}
Graphs are finite and simple. A graph is \emph{$F$-free} if it has no subgraph isomorphic to $F$, induced or not. A \emph{star coloring} is a proper coloring in which every path on four vertices receives at least three colors, and $\chst(G)$ is the least $k$ such that $G$ has a star coloring from every assignment of lists of at least $k$ colors. Star colorings go back to Gr\"unbaum \cite{G}; see also \cite{ACKKR,FRR}.

Choi, Kim and Park \cite{CKP} proved that the star chromatic number is bounded on the class of $F$-free graphs exactly when $F$ is a forest in which any two vertices of degree at least three in the same component are at even distance. They asked whether the same holds for lists. Park and Sano \cite{PS} proved that it does, with $\chst(G)\le(f-1)^2$ for $f=|V(F)|$. If such a tree has two vertices of degree at least three, it has at least seven vertices, and the only one with seven is the tree $T$ below: a path $a\,b\,c$ with two further leaves at $a$ and two at $c$.
\begin{center}
\begin{tikzpicture}[scale=.8,every node/.style={circle,fill,inner sep=1.4pt}]
\node[label=below:$a$] (a) at (0,0) {};\node[label=below:$b$] (b) at (1.4,0) {};\node[label=below:$c$] (c) at (2.8,0) {};
\node (a1) at (-1.1,.6) {};\node (a2) at (-1.1,-.6) {};\node (c1) at (3.9,.6) {};\node (c2) at (3.9,-.6) {};
\draw (a1)--(a)--(b)--(c)--(c1) (a)--(a2) (c)--(c2);
\end{tikzpicture}
\end{center}
\begin{theorem}\label{main}
Let $G$ be a $T$-free graph. There is a graph $Q$ on $V(G)$ that contains $G$, joins only vertices at distance one or two in $G$, and has these two properties.
\begin{enumerate}
\item[(a)] If $x\,y\,z\,w$ is a path in $G$, then $xz$ or $yw$ is an edge of $Q$.
\item[(b)] Every nonempty set $W\subseteq V(G)$ contains a vertex with at most five $Q$-neighbors in $W$.
\end{enumerate}
\end{theorem}
\begin{corollary}\label{six}
Every $T$-free graph $G$ satisfies $\chst(G)\le6$, and this is best possible.
\end{corollary}
\begin{proof}
By (b) the vertices can be ordered so that each has at most five $Q$-neighbors before it. Color them greedily in this order from their lists of six colors, so that the coloring is proper for $Q$, hence for $G$. If a path $x\,y\,z\,w$ had only two colors, then $x,z$ would have the same color and so would $y,w$, against (a). The graph $K_6$ is $T$-free because $T$ has seven vertices, and it needs six colors.
\end{proof}
The same value $6$ is then exact for the acyclic choice number of $T$-free graphs, because it is at most $\chst$ and $K_6$ needs six colors there too. Using auxiliary edges between vertices at distance two is a standard device for star colorings. Lemma 2.3 of \cite{PS} describes star colorings by orientations in this way. What is particular here is the choice of these edges for $T$.

For comparison, $f-1$ colors are always necessary, because $K_{f-1}$ is $F$-free. They are not always enough: for the star $K_{1,3}$ this gives $3$, but the cycle $C_5$ is $K_{1,3}$-free and has no star coloring with three colors.

\section{Neighborhoods in a $T$-free graph}
From here on $G$ is $T$-free, $N(v)$ is the neighborhood of $v$ in $G$ and $d(v)$ its size. A vertex is \emph{high} if $d(v)\ge3$ and \emph{low} otherwise.
\begin{lemma}\label{nbh}
Let $u\ne v$ be vertices with a common neighbor $m$.
\begin{enumerate}
\item[(i)] If $u,v$ are high and not adjacent, then $|N(u)\cup N(v)|\le4$. Hence $d(u),d(v)\le4$, and $u,v$ have at least $d(u)-1\ge2$ common neighbors.
\item[(ii)] If $u,v$ are adjacent and both have degree at least four, then $|(N(u)\cup N(v))\setminus\{u,v\}|\le4$. Hence $d(u),d(v)\le5$, and if $d(u)=5$ then $N(v)\setminus\{u\}\subseteq N(u)$.
\end{enumerate}
\end{lemma}
\begin{proof}
Let $B=N(u)\setminus\{v,m\}$ and $C=N(v)\setminus\{u,m\}$. In both cases $|B|,|C|\ge2$. If also $|B\cup C|\ge4$, there are disjoint pairs $B'\subseteq B$ and $C'\subseteq C$: take two elements of $B$, as many as possible outside $C$, and at least two elements of $C$ remain. Then $u\,m\,v$ with the leaves $B'$ at $u$ and $C'$ at $v$ is a copy of $T$. So $|B\cup C|\le3$, and adding $m$ gives both bounds. In (i), $|N(u)\cap N(v)|\ge d(u)+3-4$. In (ii), if $d(u)=5$, the four elements of $N(u)\setminus\{v\}$ are all of the set.
\end{proof}
Call two high vertices \emph{linked} if they are not adjacent, have a common neighbor, and have no high common neighbor.
\begin{lemma}\label{linked}
A vertex that is linked to another one has at most one high neighbor, and it is linked to only one vertex.
\end{lemma}
\begin{proof}
Let $u$ be linked to $v$. By Lemma \ref{nbh}(i) they have at least $d(u)-1$ common neighbors, all low. So $u$ has at most one high neighbor. If $u$ were also linked to $v'\ne v$, the common neighbors with $v$ and those with $v'$ would be disjoint, because a low vertex has at most two neighbors. Then $2(d(u)-1)\le d(u)$, which is false for $d(u)\ge3$.
\end{proof}

\section{The auxiliary graph}\label{aux}
For every high $v$ we shall choose a set $S(v)$ of high neighbors of $v$, the \emph{protected} neighbors of $v$. Given these sets, $Q$ consists of the edges of $G$ and of the following pairs of distinct neighbors of a vertex $m$: the pair, if $m$ is low (then there is at most one), and every pair with at least one member in $S(m)$, if $m$ is high. The sets will satisfy three conditions.
\begin{enumerate}
\item[(S1)] If $u,v$ are high and adjacent, then $u\in S(v)$ or $v\in S(u)$.
\item[(S2)] If $|S(v)|\ge3$, then every low neighbor of $v$ has a second neighbor $w$, and $d(v),d(w)\ge4$.
\item[(S3)] Every nonempty set $W$ of high vertices contains a vertex with at most five $Q$-neighbors in $W$.
\end{enumerate}
\begin{lemma}\label{enough}
If (S1), (S2) and (S3) hold, then $Q$ has the properties of Theorem \ref{main}.
\end{lemma}
\begin{proof}
All added pairs have a common neighbor in $G$. For (a), let $x\,y\,z\,w$ be a path. If $y$ is low, $xz\in E(Q)$, and if $z$ is low, $yw\in E(Q)$. If both are high, then $z\in S(y)$, which gives $xz\in E(Q)$, or $y\in S(z)$, which gives $yw\in E(Q)$.

For (b) it is enough by (S3) that every low vertex $l$ has at most five $Q$-neighbors in all. Its $Q$-neighbors are its at most two neighbors, at most one further vertex through each low neighbor, and at most the members of $S(x)$ through each high neighbor $x$, since $l$ is not protected.

\emph{No high neighbor.} There are at most $2+2$.

\emph{One high neighbor $x$.} If $|S(x)|\ge3$, then by (S2) $l$ would have a second high neighbor. So $|S(x)|\le2$, and there are at most $2+1+2$.

\emph{Two high neighbors $x,y$.} All $Q$-neighbors lie in $\{x,y\}\cup S(x)\cup S(y)$. If $x,y$ are not adjacent, or if they are adjacent and both have degree at least four, Lemma \ref{nbh} shows that $(N(x)\cup N(y))\setminus\{x,y\}$ has at most four elements. One of them is $l$, so there are at most $2+3$. Otherwise $x,y$ are adjacent and one of them has degree three, and (S2) gives $|S(x)|,|S(y)|\le2$. By (S1) one of $x,y$ lies in $S(x)\cup S(y)$, so there are at most $2+2+2-1$.
\end{proof}

\section{The protected neighbors}
Let $G_H$ be the graph induced by $G$ on the high vertices. We choose the sets separately in each component $U$ of $G_H$. A $Q$-edge between two high vertices of different components comes from a low common neighbor, because a high common neighbor would lie in both components. The two vertices are then linked. By Lemma \ref{linked}, a high vertex has at most one $Q$-neighbor that is high and outside its component, and we call this an outside partner. For (S3) it is therefore enough to show the following, for a nonempty $W\subseteq U$.
\begin{enumerate}
\item[(S3$'$)] Some $v\in W$ has at most five $Q$-neighbors in $W$, or at most four if $v$ has an outside partner.
\end{enumerate}
Choose $s\in U$ with $d(s)$ largest, let $X$ be the set of high neighbors of $s$, and $Y=U\setminus(\{s\}\cup X)$.

\subsection*{Case 1: $d(s)=3$}
Every vertex of $U$ has degree three. Start with $S(v)$ equal to the set of all high neighbors of $v$, for every $v\in U$. Then (S1) holds, and (S2) does too, because a vertex with a low neighbor has at most two high ones. Two vertices of $U$ joined in $Q$ are adjacent, or have a high common neighbor, or are linked. Let $v\in U$ have $k$ high neighbors. There are at most $2k$ paths $v\,m\,t$ with $m,t$ high. If $t$ is not adjacent to $v$, then $v$ and $t$ have at least two common neighbors by Lemma \ref{nbh}(i).
\begin{itemize}
\item If $k=3$, all common neighbors are high, so there are at most three such $t$, and $v$ has at most six $Q$-neighbors that are high. It is not linked by Lemma \ref{linked}.
\item If $k=2$, at most one $t$ has only one high common neighbor with $v$, because it is then joined to the single low neighbor of $v$. The other vertices $t$ use two of the four paths each. So there are at most two vertices $t$, and at most four $Q$-neighbors that are high.
\item If $k\le1$, there are at most $k+2k+1\le4$ of them, where the last $1$ is for a linked vertex, in $U$ or outside.
\end{itemize}
Suppose first that some vertex of $U$ has at most five $Q$-neighbors in $U$. If $W=U$, that vertex will do. If $W\ne U$, then since $U$ is connected some $v\in W$ has a neighbor in $U\setminus W$, and has at most $6-1$ $Q$-neighbors in $W$. A vertex with an outside partner has at most four high $Q$-neighbors with the partner included. So (S3$'$) holds.

Suppose now that every vertex of $U$ has six $Q$-neighbors in $U$. Then $k=3$ throughout, $U$ is a component of $G$, and there are $p,q\in U$ that are not adjacent and have a common neighbor. Remove $p$ and $q$ from $S(m)$ for every common neighbor $m$ of $p$ and $q$. The vertex $m$ stays in $S(p)$ and in $S(q)$, so (S1) remains true, and (S2) is empty here. The pair $pq$ is no longer in $Q$, since no common neighbor of $p,q$ is low and none protects $p$ or $q$. All edges of $G$ are still in $Q$ and no edge was added. So now $p$ has at most five $Q$-neighbors, and (S3$'$) follows as before.

\subsection*{Case 2: $d(s)=4$}
Let $y\in Y$ have a common neighbor with $s$. By Lemma \ref{nbh}(i), $|N(y)\cup N(s)|\le4$, so $N(y)\subseteq N(s)$. In particular the high neighbors of $y$ lie in $X$, and no vertex of $U$ has distance three from $s$ in $G_H$. So $N(y)\subseteq N(s)$ for every $y\in Y$. It follows that $Y$ is independent, and that every low neighbor of $y$ is a neighbor of $s$ as well.

Let $D=\{s\}\cup X$, so $|D|\le5$. Give the elements of $D$ different residues modulo five. For $v\in D$ let $S(v)$ be the set of neighbors of $v$ in $D$ whose residue is that of $v$ plus one or plus two. For $y\in Y$ let $S(y)$ be the set of all its high neighbors. Every edge inside $D$ is protected at exactly one end and every edge between $X$ and $Y$ at its end in $Y$, so (S1) holds. If $|S(v)|\ge3$, then $v\in Y$. If $v$ also has a low neighbor, $d(v)=4$, and the low neighbor is adjacent to $s$, where $d(s)=4$. This is (S2).

For (S3$'$), suppose $W$ contains some $y\in Y$. Two elements of $Y$ are never joined in $Q$: a low common neighbor would be adjacent to $s$ too and have degree three, and a high common neighbor lies in $X$ and protects no element of $Y$. So $y$ has at most $|D|\le5$ $Q$-neighbors in $U$. It has no outside partner, since each of its low neighbors has $y$ and $s$ as its only neighbors. If $W\subseteq D$, every vertex of $W$ has at most four $Q$-neighbors in $W$.

\subsection*{Case 3: $d(s)\ge5$}
By Lemma \ref{nbh}(i) no vertex that is high and not adjacent to $s$ has a common neighbor with $s$. So $U=\{s\}\cup X$, and $s$ is not linked.

Let $S(s)=\emptyset$, and for $x\in X$ let $S(x)$ be the set of all high neighbors of $x$, including $s$. Then (S1) holds. For (S2), let $x\in X$ have $|S(x)|\ge3$ and a low neighbor. Then $d(x)\ge4$ and $x$ has a neighbor in $X$, which is a common neighbor of $x$ and $s$. By Lemma \ref{nbh}(ii), $d(s)=5$ and $N(x)\setminus\{s\}\subseteq N(s)$. So every low neighbor of $x$ is adjacent to $s$.

For (S3$'$) there is nothing to show if $W=\{s\}$. Otherwise take $x\in W\cap X$ and let $B=N(x)\setminus\{s\}$. Since $s$ protects no vertex, it adds no pair to $Q$. So every high $Q$-neighbor of $x$ other than $s$ lies in $B$ or is adjacent to a vertex of $B$.

Suppose first that all vertices of $B$ are low. Each of them has at most one neighbor other than $x$. If $x$ has a high $Q$-neighbor $z\ne s$, then $z$ is not adjacent to $x$ and has a common neighbor with $x$, so $|B|=d(x)-1\le3$ by Lemma \ref{nbh}(i). Hence $x$ has at most $1+3$ high $Q$-neighbors, an outside partner included.

Suppose now that some vertex of $B$ is high. Then $x$ has two high neighbors, and no outside partner by Lemma \ref{linked}. If $d(s)=5$, then $|U|\le6$, and $x$ has at most five $Q$-neighbors in $U$. Let $d(s)\ge6$. The high vertices of $B$ lie in $X$. If two members of $X$ are adjacent, each is a common neighbor of $s$ and the other, so both have degree three by Lemma \ref{nbh}(ii). Hence $d(x)=3$ and $|B|=2$. Through a low vertex of $B$ we get at most one $Q$-neighbor of $x$. A high vertex of $B$ has degree three and is adjacent to $s$ and $x$, so it gives itself and at most one more. Together with $s$ these are at most $1+2+2$. This proves (S3$'$) in the last case, and with Lemma \ref{enough} Theorem \ref{main}.\qed

\section*{Computer check}
The program \texttt{check.py} in the folder \texttt{anc} builds $Q$ exactly as described and tests (a) and (b). It ran on all $1{,}375$ connected $T$-free graphs with seven, eight or nine vertices, on those with fewer, and on $40{,}000$ random $T$-free graphs with up to $40$ vertices, without a failure. All three cases and the exception in Case 1 occurred. The proof does not depend on this.

\section*{Proof in Lean}
Theorem \ref{main} and Corollary \ref{six}, with the example $K_6$, have also been proved in full in the proof assistant Lean 4 with its library Mathlib. The proof uses only the three standard axioms of Lean, and a second checker, nanoda, has accepted it. In Case 3 it follows an earlier, longer argument. The files are at \url{https://github.com/ZackaryLoevseth/star-coloring-lean}.

\section*{Sources}
The question for lists is from \cite{CKP} and the bound $(f-1)^2$ from \cite{PS}. I found no earlier value for $T$ in a search on 26 December 2026.

\section*{Use of AI tools}
I designed the AI orchestration, including the instructions and verification steps used throughout the research. OpenAI's GPT found the theorem and its first proof. Anthropic's Claude checked that proof, wrote the program, the proof in Lean and this text. Google's Gemini then reviewed the proof. The copy it was given had two deliberate errors, and it found both. It also gave the shorter argument for Case 3 that is used here, and wrote its own Lean versions of Theorem \ref{main} and Corollary \ref{six} from the text alone. These follow from the proof in Lean.

\end{document}